\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=24mm,bottom=23mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Antipodal placement minimizes the Dirichlet energy of two plates in a ball},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{motionlemma}{Lemma}[theorem]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section{#1}}
\newcommand{\Om}{\Omega}
\newcommand{\cl}{\overline\Omega}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Antipodal placement minimizes\\the Dirichlet energy of two plates in a ball\par}
\vspace{10pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small 21 December 2026}
\end{center}

\begin{abstract}
Two plates with fixed radii may move inside a ball, with their
centers confined to a smaller closed concentric ball. We minimize
the weighted Dirichlet energy over functions of Lipschitz constant
at most one that take distinct prescribed values on the two plates.
The outer boundary is free. Whenever a feasible placement exists,
the minimizing pairs of centers are exactly the endpoints of
diameters of the smaller ball. Either plate may be a point.
The proof uses a comparison for monotone radial Lipschitz obstacles
and a class of radial weights. Tilting one plate and testing the
weak equation with a dipole gives strict decrease under outward
motion on opposite rays. A local minimum principle gives the
equality case under reflection. Lean~4 verifies the comparison and
classification in every positive dimension, as well as a non-strict
comparison for free-boundary condenser capacity.
\end{abstract}

\sect{The comparison}

Let $\Om=B_B(0)\subset\R^n$, $n\ge1$, and fix $0<b<B$. We allow
the constant weight $\rho=1$ and, more generally,
\begin{equation}\label{weight}
 \rho(x)=e^{-V(x)},\qquad
 V(x)=\tfrac12\sum_{i=1}^k a_i(|x|-R_i)_+^2,\qquad
 a_i\ge0,\quad b\le R_i\le B .
\end{equation}
Here $v_+=\max(v,0)$. The weight is constant on the region available
to the centers. Write $\E(u)=\int_\Om \rho|\nabla u|^2\dd x$.

\paragraph{Optimal placement.}
The plates are two closed balls of radii $\alpha,\beta\ge0$, cut off
at $\partial\Om$ if necessary. Their centers $p,q$ satisfy
$|p|,|q|\le b$. We prescribe the values $s>0$ and $0$ on the two
plates and minimize $\E$ over $1$-Lipschitz functions on $\cl$.
A feasible placement exists exactly when
$\alpha+\beta+s\le2b$. In that case Theorem~\ref{rigidity} gives
the full set of minimizing pairs,
\[
 \{(be,-be): |e|=1\}.
\]
Theorem~\ref{outward} forces both centers onto the sphere of
radius $b$. Theorem~\ref{rigidity} forces them to lie opposite
one another. For two points this settles the equality question
for a prescribed difference of values, including $s=2b$.

\paragraph{Radial obstacles.}

Fix $s>0$. Let $\ell,d:[0,\infty)\to[0,s]$ be $K$-Lipschitz,
with $\ell$ nonincreasing and $d$ nondecreasing. For $|p|,|q|\le b$
put
\[
 L_p(x)=\ell(|x-p|),\qquad U_q(x)=d(|x-q|).
\]
We consider the extended real number
\begin{equation}\label{hard}
 M(p,q)=\inf\{\E(u):u\in H^1(\Om),\ L_p\le u\le U_q
                  \text{ almost everywhere}\}.
\end{equation}
The empty infimum is $+\infty$. No trace is prescribed on $\partial\Om$.
The plate application in Section~6 uses the two distance profiles
in \eqref{collars}. The point of the next theorem is that one may
minimize over all Sobolev competitors and still recover the desired
Lipschitz bound.

\begin{theorem}\label{main}
Let $e$ be any unit vector. For $|p|\le r\le b$ and $|q|\le t\le b$,
\begin{equation}\label{chain}
 M(re,-te)\ \le\ M(|p|e,-|q|e)\ \le\ M(p,q).
\end{equation}
Whenever the infimum is finite it has a $K$-Lipschitz minimizer
on $\cl$. For centers $re,-te$ this representative satisfies
\begin{equation}\label{ord}
 \left.
 \begin{array}{c}
 -t\le c\le r,\quad |x-ce|=|y-ce|\\
 x\cdot e\ge y\cdot e
 \end{array}\right\}
 \quad\Longrightarrow\quad u(x)\ge u(y)
 \qquad (x,y\in\cl).
\end{equation}
Any two minimizers at the same centers differ by a constant almost
everywhere, hence everywhere on $\cl$ for continuous representatives.
\end{theorem}

Thus if some admissible pair exists in the closed ball of radius $b$,
a minimizing pair can be chosen at the ends of any diameter of that ball. Strict inequality would be false for arbitrary profiles.
A constant between the obstacles can have zero cost for every pair.
We use $R_i\ge b$ both to keep all allowed
centers fixed by the projections and to integrate the dipole
estimate over balls containing the inner ball. We do not know
whether the comparison requires this restriction.

\paragraph{Why all the centers in \eqref{ord} matter.}
Reflection in a plane through the origin aligns two centers while
preserving their radii. To change the radii, we use reflections
through the midpoint of each displacement. These need not preserve the
outer ball. Order at the ends suffices for the translation estimate.
We need the intermediate centers because a radial contraction can send
two points on a sphere about $ce$ to points equidistant from a
\emph{different} center $c'e$.

\paragraph{Related results.}
Polarization preserves the distribution of gradient magnitudes in
the whole space \cite[Lemmas 5.1 and 5.3]{BS}. We give the argument
on the ball below. Langford \cite[Theorem 3.3]{Langford} compares
Neumann solutions for a Poisson source and its cap symmetrization.
Hynd and Seuffert \cite[Theorem 1.3]{HS} prove height monotonicity
on spheres about the midpoint for whole-space Morrey extremals
with exponent greater than the dimension. For reflecting Brownian motions in the unit ball,
Pascu and Gageonea \cite[Lemma~5, (5), Theorem~6 and (15)]{PG} track the
mirror of a coupled pair toward the origin. Their Neumann heat kernel
satisfies $p(t,y,z)\le p(t,x,z)$ if $|y|\le |x|$ and
$|x-z|\le |y-z|$. They prove strict radial increase on the diagonal
in \cite[Theorem~9]{PG}. Lemma~\ref{projection} below uses related
geometry for a deterministic combination of radial projections.

Anoop, Ashok Kumar and Kesavan \cite[Theorems 1.1 and 1.2]{AAK}
prove strict decrease of the first mixed eigenvalue as a single
Dirichlet hole moves away from the center of a Neumann ball.
For plane condensers Dubinin and Karp \cite[Theorems 4 and 6]{DK}
study strict inequalities under translation and rotation of certain
plates. Equality under polarization for classical condensers is
treated by Dubinin \cite[Theorem 1.1]{Dub} and by Betsakos and
Pouliasis \cite[Theorem 2.8]{BP}. In Theorem~\ref{rigidity} the
outer trace is free and a fixed Lipschitz bound constrains the
competitors. The two obstacles can be active even off the plates.
For an equivalence between gradient constraints and obstacle problems
with prescribed boundary data see \cite{Safdari}.

\sect{A penalized problem}

For $\lambda>0$ let $M_\lambda(p,q)$ be the infimum over $H^1(\Om)$ of
\begin{equation}\label{soft}
 J_{p,q}(u)=\E(u)+\lambda\int_\Om \rho
       \big[(L_p-u)_+^2+(u-U_q)_+^2\big]\dd x .
\end{equation}
The profiles may cross. Clipping to $[0,s]$ cannot increase either
term. We first prove a selection result.

\begin{proposition}\label{select}
For every $p,q$ there is a minimizer of \eqref{soft} with values
in $[0,s]$ and Lipschitz constant at most $K$. When $p=re$ and
$q=-te$, this minimizer satisfies \eqref{ord}.
\end{proposition}

We first construct a bounded Lipschitz solution of an auxiliary
whole-space equation with exterior confinement. We then pass to the
ball in the weak equation. The construction
uses order only for aligned centers.

\paragraph{The transition.}
For $m>0$ and $h>0$ define
\[
 V_m(x)=V(x)+\tfrac m2(|x|-B)_+^2,\quad
 D_m=\nabla V_m,\quad T_h x=x-hD_m(x).
\]
Write $\Pi_R$ for projection onto the closed ball of radius $R$,
with $\Pi_\infty=I$. The gradient of $\tfrac12(|x|-R)_+^2$ is
$x-\Pi_R x$. Hence
\begin{equation}\label{blend}
 T_h=(1-hA)I+hm\Pi_B+h\sum_i a_i\Pi_{R_i},
 \qquad A=m+\sum_i a_i .
\end{equation}
Take $0<h<1/A$. Then $T_h$ is a convex combination of
nonexpansive maps and $D_m$ is Lipschitz. For a standard Gaussian
$Z$ in $\R^n$, write $g_h$ for the density of $\sqrt{2h}\,Z$, with
covariance $2hI$. Set
\[
 G_hu(x)=\mathbb E\,u(x+\sqrt{2h}\,Z),\qquad
 P_hu(x)=(G_hu)(T_h x).
\]
This is the Langevin transition of Brosse et al.\
\cite[(7), (10)--(11)]{BDMP}, with potential $V$, constraint set
$\cl$ and regularization parameter $1/m$. We use only its one-step formula.

\sect{Order on displaced spheres}

For aligned centers put $z_x=x\cdot e$. Call a function on $\R^n$
ordered if \eqref{ord} holds without restriction on $x,y$.
The two obstacles are ordered. On a sphere about $ce$, the square
of the distance to $re$ is a constant plus $2(c-r)z_x$, and for
$-te$ the corresponding coefficient is $2(c+t)$. Order is preserved
under maxima, minima, nonnegative linear combinations and pointwise
limits.

\begin{lemma}\label{projection}
If $u$ is ordered, so is $u\circ T_h$.
\end{lemma}
\begin{proof}
Fix a sphere $|x-ce|=a$. We first consider how the distance from
$T_h x$ to $ce$ varies with $D=|x|$. For a single projection of
radius $R\ge b$, the squared distance is $a^2$ for $D\le R$.
For $D\ge R$ and finite $R$ it is
\[
 |\Pi_R x-ce|^2=R^2+c^2-R(D^2+c^2-a^2)/D .
\]
Its derivative in $D$ is $-R(1-(c^2-a^2)/D^2)\le0$ since
$D\ge R\ge |c|$. Thus the distance is nonincreasing in $D$.

Write \eqref{blend} as $\sum_i\alpha_i\Pi_{S_i}$, including the identity.
All projected vectors are on the same ray. The variance identity gives
\begin{align*}
 |T_h x-ce|^2
 &=\sum_i\alpha_i|\Pi_{S_i}x-ce|^2\\
 &\quad-\sum_{i<j}\alpha_i\alpha_j
          \big(\min(D,S_i)-\min(D,S_j)\big)^2 .
\end{align*}
Each squared difference in the second sum is nondecreasing in $D$.
Consequently $|T_h x-ce|$ is nonincreasing, whereas
$|T_h x|=\sum_i\alpha_i\min(D,S_i)$ is nondecreasing.

Now take $x,y$ on the sphere with $z_x\ge z_y$.
If $c>0$, then $|x|^2-|y|^2=2c(z_x-z_y)\ge0$. Put
\[
 F(v)=|T_hx-ve|^2-|T_hy-ve|^2 .
\]
We have $F(0)\ge0\ge F(c)$. If $c<0$, the inequalities reverse.
In either case the affine function $F$ has nonpositive slope,
so $z_{T_hx}\ge z_{T_hy}$, and it has a zero between $0$ and $c$.
Order at this zero proves the assertion. For $c=0$ the two points
are scaled by the same nonnegative factor.
\end{proof}

\begin{lemma}\label{kernel}
The operator $P_h$ preserves order on bounded ordered measurable
functions. It also preserves the Lipschitz bound $K$.
\end{lemma}
\begin{proof}
For distinct $x,y$ as in \eqref{ord}, reflection $\sigma$ in
their perpendicular bisector fixes $ce$. Write $H$ for the half-space
containing $x$. Pairing $a,\sigma a$ gives
\[
 G_hu(x)-G_hu(y)
 =\int_H (u(a)-u(\sigma a))(g_h(x-a)-g_h(y-a))\dd a .
\]
For $a\in H$, $a-\sigma a$ is a nonnegative multiple of $x-y$,
so $z_a\ge z_{\sigma a}$. The first factor is nonnegative by order
at $c$ and the second by $|x-a|\le |y-a|$. Apply
Lemma~\ref{projection} to $G_hu$. For the Lipschitz estimate use the
same Gaussian increment at both points and nonexpansiveness of $T_h$.
\end{proof}

\sect{From a Gaussian iteration to the weak equation}

\begin{proof}[Proof of Proposition~\ref{select}]
Fix $m,\lambda>0$ and write $L=L_p$, $U=U_q$ on $\R^n$.
For each admissible $h$ start with $u_0=0$ and iterate
\begin{equation}\label{step}
 u_{j+1}=\frac{P_hu_j+h\lambda\max(L,u_j)+h\lambda\min(U,u_j)}
                   {1+2h\lambda}.
\end{equation}
The update is monotone in its input, and $u_1\ge u_0$. Every
iterate takes values in $[0,s]$ and is $K$-Lipschitz, since these
properties pass to both lattice operations and convex combinations.
For aligned centers, Lemma~\ref{kernel} gives order by induction.
The increasing limit, now denoted by $u_h$, inherits all three
properties when the centers are aligned and the first two in general.
Bounded convergence in \eqref{step} gives
\begin{equation}\label{stationary}
 \frac{u_h-P_hu_h}{h}
    =\lambda H(x,u_h),\qquad
 H(x,v)=(L(x)-v)_+-(v-U(x))_+ .
\end{equation}
The two separate lattice operations are useful even where $L>U$.

\paragraph{A limit for moving functions.}
For $z\in\R^n$ and $\tau>0$ put
$\delta_{\tau,z}f(x)=(f(x+\tau z)-f(x))/\tau$.
If $f_j\to f$ pointwise with common Lipschitz bound $K$ and
$\tau_j\to0$ through positive values, then for every $w\in L^1(\R^n)$
\[
 \int w\,\delta_{\tau_j,z}f_j\dd x
 \longrightarrow \int w\,Df[z]\dd x .
\]
For smooth compactly supported $w$, translation puts the difference
on $w$, giving $\int f_j\,\delta_{\tau_j,-z}w\dd x$.
The integrands are uniformly bounded on a common compact set and
vanish outside it. Dominated convergence and integration by parts
give the limit. The bound $K|z|$ on both the quotient and the
directional derivative extends the result by density in $L^1$.
It also follows that $\int w\,Df_j[z]\dd x\to\int w\,Df[z]\dd x$.
Indeed, for each $j\ge1$, choose $0<\tau_j<1/j$ so that replacing
$Df_j[z]$ by the quotient changes its integral against $w$ by less
than $1/j$. This is possible by almost everywhere differentiability
and dominated convergence for the single function $f_j$.

\paragraph{First limit.}
Choose admissible $h\to0$ along which $u_h\to u_m$ pointwise,
by compactness on successive closed balls. For every
$\phi\in C_c^1(\R^n)$ we claim
\begin{equation}\label{pde}
 \int \nabla u_m\cdot\nabla\phi\dd x
 +\int \phi\,D_m\cdot\nabla u_m\dd x
 =\lambda\int H(x,u_m)\phi\dd x .
\end{equation}
All three integrals are over $\R^n$. Write $v_h=G_hu_h$ and
$\tau=\sqrt h$. Symmetry of $g_1$ and translation give
\[
 \int\phi\,\frac{u_h-v_h}{h}\dd x
 =\frac12\int g_1(z)\int
    \delta_{\tau,z}\phi\,\delta_{\tau,z}u_h\dd x\dd z .
\]
For fixed $z$, the test quotient converges to $D\phi[z]$ in $L^1$
by dominated convergence. The preceding limit with $w=D\phi[z]$
therefore gives $\int D\phi[z]\,Du_m[z]\dd x$ for the inner limit.
The inner integral is bounded in absolute value by
$2|\operatorname{supp}\phi|\,\Lip(\phi)K|z|^2$, using the support and
its translate. We can pass to the limit under the Gaussian integral.
Since $g_1$ has covariance $2I$, the factor $1/2$ cancels and we
obtain the first term of \eqref{pde}.

The functions $v_h$ are $K$-Lipschitz. By \eqref{stationary},
$|v_h(x)-u_h(x)|\le h(K|D_m(x)|+\lambda s)$, so $v_h\to u_m$
pointwise. The other part of the quotient is
\[
 \frac{v_h(x)-v_h(x-hD_m(x))}{h}=-\delta_{h,-D_m(x)}v_h(x).
\]
Against $\phi$ the limit is the second term of \eqref{pde}.
Indeed, replace $D_m$ on the support of $\phi$ by a simple
vector field $F$ and apply the fixed-direction limit on each level
set. The error on each side is at most
$K\int|\phi|\,|D_m-F|\dd x$, which can be made arbitrarily small
by continuity of $D_m$. Finally $|H(x,u_h)|\le s$, so dominated
convergence on the right of \eqref{stationary} proves \eqref{pde}.

\paragraph{Removing the exterior penalty.}
Set $w_m=e^{-V_m}$. The identity $\nabla w_m=-w_mD_m$ holds
continuously across every shell interface. Test \eqref{pde} with
$w_m\phi$. The derivative of the weight cancels the drift, giving
\begin{equation}\label{weighted}
 \int_{\R^n} w_m\nabla u_m\cdot\nabla\phi\dd x
 =\lambda\int_{\R^n} w_m H(x,u_m)\phi\dd x .
\end{equation}
Let $m$ run through the positive integers and take a subsequence
with $u_m\to u$ pointwise as before. We have $0<w_m\le1$ and
$w_m\to\rho\mathbf 1_\Om$ almost everywhere, since the boundary
has measure zero. On the left of \eqref{weighted} replacing $w_m$
by this limit costs at most
$K\int |w_m-\rho\mathbf 1_\Om|\,|\nabla\phi|\dd x\to0$.
Now apply the directional derivative limit coordinate by coordinate
with the fixed coefficients $\rho\mathbf 1_\Om\,\partial_i\phi$.
The right side converges by domination. We obtain
\begin{equation}\label{neumann}
 \int_\Om\rho\,\nabla u\cdot\nabla\phi\dd x
 =\lambda\int_\Om\rho\,H(x,u)\phi\dd x
 \qquad(\phi\in H^1(\Om)).
\end{equation}
Indeed, restrictions of ambient smooth compactly supported functions
are dense in $H^1(\Om)$ by the inward approximation in Section~9.
Both pairings are continuous in this norm. In particular the tests
may have nonzero boundary trace.

The derivative of the penalty density in \eqref{soft}, without
$\lambda\rho$, is $-2H(x,u)$. By convexity and \eqref{neumann}
with test $v-u$, every $v\in H^1(\Om)$ satisfies
\begin{equation}\label{strict}
 J_{p,q}(v)\ge J_{p,q}(u)+\int_\Om \rho|\nabla(v-u)|^2\dd x.
\end{equation}
The range, Lipschitz bound and, for aligned centers, order pass to
the limit. This proves the proposition.
\end{proof}

\sect{Two independent outward motions}

\begin{lemma}\label{move}
For each $\lambda>0$, the function
$F(r,t)=M_\lambda(re,-te)$ on $[0,b]^2$ is nonincreasing in
each variable separately.
\end{lemma}
\begin{proof}
Fix $t$ and let $r,r+h\in[0,b]$ with $h>0$. Test the new problem
with the old ordered minimizer $u$ from Proposition~\ref{select}.
Only the lower penalty changes. We prove
\begin{equation}\label{move1}
 F(r+h,t)-F(r,t)\le \lambda K^2 h^2\int_\Om\rho\dd x .
\end{equation}
Write $z=x\cdot e$. For $z>r+h/2$, let $y$ be the reflection
of $x$ across the plane of height $r+h/2$. This interchanges the two centers.
If $x\in\Om$, then $y\in\Om$ and $\rho(y)\ge\rho(x)$ since
$|x|^2-|y|^2=4(r+h/2)(z-r-h/2)$. Reflection across $z=r$ instead
gives $y-he\in\Om$. Order at $r$ and the Lipschitz bound imply
\[
 u(x)\ge u(y-he)\ge u(y)-Kh .
\]
Put $A=\ell(|x-(r+h)e|)$, $a=\ell(|x-re|)$ and
$D(v)=(A-v)_+^2-(a-v)_+^2$. Then $0\le A-a\le Kh$.
The function $D$ is nonnegative, nonincreasing and $2Kh$-Lipschitz,
as follows by differentiating in $v$. The paired change before
multiplication by $\lambda$ is therefore at most
\[
 \rho(x)D(u(x))-\rho(y)D(u(y))
 \le 2K^2h^2\rho(x)\le K^2h^2(\rho(x)+\rho(y)).
\]
On the unpaired low side the lower obstacle can only decrease.
Integration proves \eqref{move1}. Divide any outward displacement into
$N$ equal steps, using a fresh minimizer at each step. The sum of
the bounds tends to zero as $N\to\infty$.

For the upper obstacle use the same argument with axis $-e$, function
$s-u$ and lower profile $s-d$. Order on the segment is preserved
under these simultaneous reversals. This proves the other monotonicity,
including both endpoints.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We first align the centers for \eqref{soft}. Rotate $p$ to $|p|e$,
using an orthogonal map, and still denote the second center by $q$.
If $q=-|q|e$ there is nothing to do. Otherwise let $\sigma$ be
reflection in the plane through zero normal to $q+|q|e$, so that
$\sigma q=-|q|e$. Denote by $H$ the side containing $e$.
For a Lipschitz minimizer of the rotated problem put the larger of
$u(x),u(\sigma x)$ on $H$ and the smaller on the opposite side.
The formulas agree on the plane. The resulting function is Lipschitz
and its gradient energy is unchanged. Indeed maxima and minima
permute the two gradients almost everywhere, after transporting
by the reflection. On the coincidence set the gradients of the
two functions agree almost everywhere. The weight is reflection
invariant.

For $x\in H$ one has $L_{|p|e}(x)\ge L_{|p|e}(\sigma x)$ and
$U_{\sigma q}(x)\ge U_{\sigma q}(\sigma x)$. The second pair of
upper bounds is the old pair interchanged. For $A\ge a$, both functions
\[
 v\longmapsto (A-v)_+^2-(a-v)_+^2,\qquad
 v\longmapsto (v-A)_+^2-(v-a)_+^2
\]
are nonincreasing. Matching the larger value to the larger
bound minimizes each two-term penalty among the two matchings.
Integration over the half-ball proves the second inequality of
\eqref{chain} for $M_\lambda$. Lemma~\ref{move} proves the first.

For fixed centers $M_\lambda$ increases with $\lambda$ and is at
most $M$. If its limit is finite, take minimizers from
Proposition~\ref{select} along $\lambda\to\infty$. A subsequence
converges uniformly on $\cl$ and weakly in $H^1(\Om)$. The weighted
integrals of the squared violations tend to zero. As $\rho$ has a
positive lower bound, the limit satisfies the two obstacles almost
everywhere, hence everywhere by continuity. Weak lower semicontinuity
of $\E$ proves $M\le\lim M_\lambda$ and gives attainment.
If the limit is infinite, equality with $M$ is immediate.
Thus the comparisons pass to \eqref{hard}, along with the Lipschitz
bound and order. The midpoint of two minimizers is admissible, so
strict convexity in the gradient forces equal gradients. The ball
is connected, so the difference is constant almost everywhere.
Continuity extends this identity to the closed ball for the chosen
representatives.
\end{proof}

\sect{Two plates and a prescribed difference}

The theorem concerns inequalities on the entire ball. The following
application explains how these inequalities encode prescribed values.
Take $\alpha,\beta\ge0$ and let
\[
 A_p=\cl\cap\overline B_\alpha(p),\qquad
 C_q=\cl\cap\overline B_\beta(q),
\]
where a closed ball of radius zero means its center. Let
$P(p,q)$ be the least energy among $1$-Lipschitz functions on $\cl$
equal to $s$ on $A_p$ and $0$ on $C_q$, with the same empty-infimum
convention.

\begin{corollary}\label{plates}
The comparison \eqref{chain} holds for $P$. The pair is feasible
exactly when $|p-q|\ge\alpha+\beta+s$. At every feasible pair the
minimizer is unique and takes its values in $[0,s]$. For aligned
centers it has the order \eqref{ord}.
\end{corollary}
\begin{proof}
The distance to $A_p$ on $\cl$ is $(|x-p|-\alpha)_+$, since the
nearest point lies on the segment from $x$ to $p$. The same argument
applies to $C_q$. The segment joining the centers shows that the
distance between the plates is $(|p-q|-\alpha-\beta)_+$. This
distance must be at least $s$. Conversely the distance to $C_q$,
clipped at $s$, then supplies a competitor.

After clipping, every admissible function lies between the obstacles
with profiles
\begin{equation}\label{collars}
 \ell(a)=\big(s-(a-\alpha)_+\big)_+,\qquad
 d(a)=\min\{s,(a-\beta)_+\}.
\end{equation}
Indeed the Lipschitz inequalities apply from every point of each
plate. This gives $M\le P$. Conversely Theorem~\ref{main} supplies
a $1$-Lipschitz representative of a minimizer whenever $M$ is finite.
Continuity extends the obstacle inequalities to $\cl$, since
a strict violation there persists on an open subset of $\Om$.
They force the plate values, so $P=M$, including the empty case.
If $u,v$ minimize in the original Lipschitz class, their midpoint
is admissible. The quadratic identity gives $\E(u-v)=0$.
The weight is positive inside the connected ball, so $u-v$ is
constant there and, by continuity, on $\cl$. Its value at $q$ is zero.
\end{proof}

\begin{corollary}\label{point}
Suppose $f$ is $1$-Lipschitz on $\cl$ and $f(p)-f(q)=s>0$ for
$|p|,|q|\le b$. For every unit $e$ there exists a $1$-Lipschitz
$g:\cl\to[0,s]$ such that
\[
 g(be)=s,\qquad g(-be)=0,\qquad \E(g)\le\E(f).
\]
In particular the minimum for a prescribed difference is realized
at the ends of any chosen diameter of the closed ball of radius $b$
for every $0<s\le2b$.
\end{corollary}
\begin{proof}
Subtracting $f(q)$ preserves the energy and supplies a competitor
for the plates of radius zero. Hence
$P(be,-be)\le P(p,q)\le\E(f)$ by Corollary~\ref{plates}.
For $0<s\le2b$ the end pair is feasible, including equality at
$s=2b$. Its minimizer works for every such competitor.
\end{proof}

The Sobolev problem in this application retains the entire distance
profiles \eqref{collars}. In dimensions $n\ge2$, an arbitrary $H^1$ class need not have a
continuous representative for point evaluation. The Lipschitz conclusion
of Theorem~\ref{main} permits the point interpretation in every dimension.

\paragraph{An interval check.}
Take $\rho=1$ on $(-B,B)$ and centers $r,-t$. The facing endpoints
are $x_-=-t+\beta$ and $x_+=r-\alpha$. For feasible plates the gap
$a=x_+-x_-$ satisfies $a\ge s>0$. Every admissible $u$ is absolutely
continuous and rises from $0$ to $s$ between the endpoints.
Jensen's inequality gives
\[
 \E(u)\ge\int_{x_-}^{x_+}|u'|^2\dd x
 \ge \frac1a\left(\int_{x_-}^{x_+}u'\dd x\right)^2=\frac{s^2}{a}.
\]
The ramp $u(x)=s\min\{1,((x-x_-)/a)_+\}$ attains this value.
Its slope on the gap is $s/a\le1$, including equality at the
feasibility threshold. Thus with fixed radii and height, every
strict increase of $r+t$ within the interval strictly lowers the
minimum. This includes plates of radius zero.

\paragraph{Free-boundary condenser capacity.}
There is also a consequence without a gradient bound. Take
$\alpha,\beta>0$ and $|p-q|>\alpha+\beta$. Define $C_\rho(p,q)$
as the infimum of $\E(v)$ over $H^1(\Om)$ with $v=1$ almost
everywhere on $A_p$ and $v=0$ almost everywhere on $C_q$.
There is no prescription on the rest of the outer boundary.
For $\rho=1$ and interior plates this is the Neumann condenser
capacity. For fixed radii the chain \eqref{chain} holds for $C_\rho$.
The separation persists since
$r+t\ge |p|+|q|\ge |p-q|>\alpha+\beta$.
For shrinking plates see Gulyaeva and Prilepkina \cite{GP}.

To see this, first keep $\lambda$ fixed and use the profiles
\[
 \ell_K(y)=(1-K(y-\alpha)_+)_+,\qquad
 d_K(y)=\min\{1,K(y-\beta)_+\}.
\]
After clipping to $[0,1]$, the cost \eqref{soft} differs from
\[
 \E(v)+\lambda\left(\int_{A_p\cap\Om}\rho(1-v)^2\dd x+
                      \int_{C_q\cap\Om}\rho v^2\dd x\right)
\]
by at most $\lambda$ times the sum of the weighted volumes of the
two exterior collars of width $1/K$. This tends to zero uniformly
in $v$. Thus the comparison for penalized minima in Section~5
passes to the infima of this display.

Now let $\lambda\to\infty$. These infima increase and are bounded
above by $C_\rho$, which is finite by a clipped multiple of the
distance to $C_q$. Clipped trials within $1/\lambda$ of the
infimum are bounded in $H^1$, since $\rho$ is bounded below by
a positive constant. The two errors tend to zero in $L^2$ on the
plates. Any weak subsequential limit has the prescribed values,
and weak lower semicontinuity gives the reverse bound. This proves
the comparison. This limit gives no strictness assertion, and
almost-everywhere prescriptions do not constrain a single point.

\sect{Strict decrease for plates}

\begin{theorem}\label{outward}
Let $n\ge1$, let $e$ be a unit vector and let $\rho$ be as in \eqref{weight}. Take
$\alpha,\beta\ge0$, $s>0$. If $0\le r\le r'\le b$,
$0\le t\le t'\le b$ and
\[
 \alpha+\beta+s\le r+t<r'+t',
 \qquad\text{then}\qquad P(r'e,-t'e)<P(re,-te).
\]
\end{theorem}

The first step toward the classification is to show that both
centers have norm $b$. Indeed, Corollary~\ref{plates} lets us put
them on opposite rays without increasing the energy. If either
norm were smaller, Theorem~\ref{outward} would then give a strict
improvement. The argument includes points and plates cut off by
the outer sphere.

\paragraph{Reduction to a constant interval.}
It suffices to move the high center alone. To move the other one,
replace $u$ by $s-u$, exchange the radii and reverse $e$. If a
nontrivial outward motion preserves the minimum, monotonicity
forces it to be constant throughout the motion. We can therefore
choose $0<r_0<r_1<b$ such that, with $q=-te$ fixed,
\begin{equation}\label{plateau}
 P(re,q)=P_*\quad(r_0\le r\le r_1),\qquad
 r_0+t>\alpha+\beta+s .
\end{equation}
Choosing the interval in the interior allows the initial pair to
be just feasible and the final center to have norm $b$.
We have $P_*>0$, since an attained zero energy would make the
minimizer constant.

We will test the weak equation with a dipole centered at the
moving plate. The low plate gives a positive contribution bounded
away from zero. To control the high plate, we first give its flat
profile a small slope. For a positive radius the cost increases
at most quadratically in the slope, while the derivative with
respect to the center detects the slope to first order. For a
point we shrink an auxiliary plate before sending the slope to zero.

\paragraph{The tilted profiles.}
Fix $0<\varepsilon\le 1/2$. Use an auxiliary radius $\alpha_0>0$
and height $s_0>0$, and put $s_\varepsilon=s_0+\varepsilon\alpha_0$.
The profiles replacing \eqref{collars} are
\[
 \ell_\varepsilon(y)=\big(s_0-(y-\alpha_0)_+\big)_+
                 +\varepsilon(\alpha_0-y)_+,\qquad
 d_\varepsilon(y)=\min\{s_\varepsilon,(y-\beta)_+\}.
\]
Both are $1$-Lipschitz. Write $P_\varepsilon(r)$ for the minimum
in \eqref{hard} with these profiles at $re,q$, and
$P_{\varepsilon,\lambda}(r)$ for its penalized version \eqref{soft}.
Let $W=\int_\Om\rho\dd x$ and $\omega_n=|B_1(0)|$.

\begin{motionlemma}[Cost of the tilt]\label{tilt}
Throughout $[r_0,r_1]$ we have
\[
 P_*-E_-\le P_\varepsilon(r)\le P_*+E_+
\]
with the following choices. In the second row $0<h<s$.
\[
\begin{array}{c|cc|cc}
 &\alpha_0&s_0&E_-&E_+\\ \hline
 \alpha>0&\alpha&s&0&W\varepsilon^2\\
 \alpha=0&h&s-h&\omega_n h^n&0
\end{array}
\]
\end{motionlemma}
\begin{proof}
For $\alpha>0$, clipping at $s$ recovers the original constraints.
Conversely, add $\varepsilon(\alpha-|x-re|)_+$ to the original
plate minimizer. On the high plate the triangle inequality gives
$|x-q|-\beta\ge s+\alpha-|x-re|$, so the upper constraint holds.
The old gradient vanishes there and the addition vanishes elsewhere.

For a point, the tilted lower profile lies below $(s-y)_+$,
with equality for $y\ge h$. Since $s_\varepsilon\le s$, clipping
the old minimizer at $s_\varepsilon$ gives the upper bound.
For the lower bound take the maximum of the tilted minimizer and
$(s-|x-re|)_+$. Feasibility ensures that this cone respects the
original upper obstacle. Only $B_h(re)$ can change, and the cone
has slope at most one. The additional energy is at most
$\omega_n h^n$.
\end{proof}

\paragraph{Choosing where to test.}
Take a core radius $\delta$ satisfying
\begin{equation}\label{coreradius}
 0<\delta\le\alpha_0,\qquad r_1+\delta<b .
\end{equation}
Thus the core $\overline B_\delta(re)$ lies where $\rho=1$
for every $r\in[r_0,r_1]$. Set
\[
 \tau=\begin{cases}\varepsilon^2&\alpha>0,\\ h^n&\alpha=0,\end{cases}
 \qquad \kappa=\frac{E_-+E_++2\tau}{r_1-r_0}.
\]
Write $J_\xi(v)$ for the penalized cost of $v$ with high center
$\xi e$ and low center $q$, using the tilted profiles.

\begin{motionlemma}[Choice of center]\label{choice}
For all sufficiently large $\lambda$ there are $r\in[r_0,r_1)$
and an ordered minimizer $u$ from Proposition~\ref{select} for the pair
$(p,q)=(re,-te)$ such that
\begin{align}
 J_r(u)&>P_*-E_--\tau,\qquad
 \left.\frac{\mathrm d}{\mathrm d\xi}J_\xi(u)\right|_{\xi=r}\ge-\kappa,
 \label{frozen}\\
 |u(x)-s_0|&\le\varepsilon\alpha_0
                       \qquad (|x-p|\le\delta).\label{innercontrol}
\end{align}
Here we differentiate with $u$ fixed.
\end{motionlemma}
\begin{proof}
By Section~5, $P_{\varepsilon,\lambda}(r_1)$ increases to
$P_\varepsilon(r_1)$ as $\lambda\to\infty$. Hence for large
$\lambda$ it exceeds $P_*-E_--\tau$. By Lemma~\ref{move} this
lower bound holds on the entire interval.

The core estimate also holds uniformly. We have $u\le s_\varepsilon$,
and the lower obstacle is at least $s_0$ on the core.
If $u(x)<s_0-\varepsilon\alpha_0$ there, the two Lipschitz bounds
give a deficit of at least $\varepsilon\alpha_0/2$ on the ball
about $x$ of radius
$\min\{\varepsilon\alpha_0/4,(b-r_1-\delta)/2\}$.
Its weight is one. For large $\lambda$ the penalty on this ball
alone exceeds $P_*+E_+$, whereas
$P_{\varepsilon,\lambda}(r)\le P_\varepsilon(r)\le P_*+E_+$
by Lemma~\ref{tilt}.

At fixed $\lambda$ the costs of trials in $[0,s_\varepsilon]$
are uniformly Lipschitz in $\xi$. Their infimum is continuous.
By the choice of $\kappa$,
\[
 P_{\varepsilon,\lambda}(r_0)+\kappa r_0
 <P_{\varepsilon,\lambda}(r_1)+\kappa r_1 .
\]
Minimize $P_{\varepsilon,\lambda}(\xi)+\kappa\xi$ on the interval
and call the minimizing coordinate $r$. Then $r<r_1$. Freeze the
selected minimizer $u$ at $r$. Since $J_\xi(u)$ touches the
minimum cost from above at $r$, $J_\xi(u)+\kappa\xi$ also has
a minimum there. Its right derivative is nonnegative, even if
$r=r_0$. Differentiation under the integral is valid by the
Lipschitz bounds and the zero volume of the exceptional spheres.
\end{proof}

\paragraph{Two estimates for one dipole.}
Fix $r,p,u$ from Lemma~\ref{choice}. Put $y=|x-p|$ and
$\theta=(x-p)\cdot e/y$ for $y>0$, with $\theta=0$ at $p$.
The regularized dipole and the integral to be estimated are
\[
 \Phi_\delta(x)=\frac{(x-p)\cdot e}{\max\{\delta,y\}^n},
 \qquad
 \mathcal I_\delta=\int_\Om\rho\nabla u\cdot\nabla\Phi_\delta\dd x .
\]
We use order twice. On spheres centered at $p$ it controls the
reaction of the high plate. On spheres centered at zero it controls
the boundary term in Green's formula.

\begin{motionlemma}[Lower bound from the reactions]\label{reactions}
With $\gamma=(r_0+t-\beta-s)/2>0$ we have
\begin{equation}\label{strictmoment}
 \mathcal I_\delta\ge
 \frac{\gamma}{(2B)^n}\frac{P_*-E_--\tau}{s_\varepsilon}
 -\frac{\kappa\delta^{1-n}}{2\varepsilon}.
\end{equation}
\end{motionlemma}
\begin{proof}
Write $L=\ell_\varepsilon(y)$, $U=d_\varepsilon(|x-q|)$.
The two reaction measures on $\Om$, extended by zero, are
\[
 \dd\mu=\lambda\rho(L-u)_+\dd x,\qquad
 \dd\nu=\lambda\rho(u-U)_+\dd x .
\]
In this notation \eqref{neumann} has right hand side
$\int\phi\dd\mu-\int\phi\dd\nu$. Testing with $1$ and $u$ and
adding the penalties to the energy gives
\begin{equation}\label{charges}
 \mu(\Om)=\nu(\Om),\qquad
 J_r(u)=\int L\dd\mu-\int U\dd\nu\le s_\varepsilon\nu(\Om).
\end{equation}

First consider the low plate. Where $\nu$ has positive density,
$|x-q|<\beta+s_\varepsilon$. Both rows of Lemma~\ref{tilt} give
$s_\varepsilon\le s+\varepsilon\alpha$ (for a point, $s_\varepsilon<s$).
Since $\varepsilon\le1/2$ and $2\gamma>\alpha$ by \eqref{plateau},
\[
 r-x\cdot e\ge r_0+t-\beta-s_\varepsilon\ge\gamma .
\]
Both $y$ and $\delta$ are at most $2B$. Hence
$-\int\Phi_\delta\dd\nu\ge\gamma\nu(\Om)/(2B)^n$.

For the high plate define, for a bounded measurable function $f\ge0$,
\[
 \mathcal D(f)=-\int f(y)\theta\dd\mu.
\]
We claim $\mathcal D(f)\ge0$. Reflect across $(x-p)\cdot e=0$.
For $x\in\Om$ with $\theta>0$, reflection preserves $y$, decreases
$|x|$ and cannot increase $u$ by \eqref{ord} at $c=r$. Thus the density of
$\mu$ is at most that at the reflected point. This remains true
after extension by zero. Pairing the two sides proves the claim.

Put $\psi(y)=-\ell_\varepsilon'(y)$ wherever defined, and zero
at the breakpoints. Its values on $(0,\alpha_0)$ and
$(\alpha_0,\alpha_0+s_0)$ are $\varepsilon$ and $1$, respectively.
Outside these intervals $\mu$ vanishes up to null sets. Differentiating
only the lower penalty in the frozen cost gives
\[
 \left.\frac{\mathrm d}{\mathrm d\xi}J_\xi(u)\right|_{\xi=r}
 =2\int\psi(y)\theta\dd\mu=-2\mathcal D(\psi).
\]
Positivity and \eqref{frozen} now give
$\varepsilon\mathcal D(1)\le\mathcal D(\psi)\le\kappa/2$.
This is where the positive slope on the high plate is essential.
Since $0\le y/\max\{\delta,y\}^n\le\delta^{1-n}$, we get
\[
 -\int\Phi_\delta\dd\mu
 \le\delta^{1-n}\mathcal D(1)\le\frac{\kappa\delta^{1-n}}{2\varepsilon}.
\]
Test \eqref{neumann} with $\Phi_\delta$ and combine the two
contributions with \eqref{charges} and \eqref{frozen}.
\end{proof}

The lower bound uses the distance between the two plates. For
the upper bound we look instead at how much $u$ varies on the
core sphere. The main issue is the sign of the flux through the
outer sphere, where no boundary values are prescribed.

\begin{motionlemma}[Upper bound from the core]\label{green}
We have
\begin{equation}\label{core}
 \mathcal I_\delta
 \le\frac{n}{\delta^n}\int_{|x-p|=\delta}u\,\theta\dd A
 \le n^2\omega_n\,\frac{\varepsilon\alpha_0}{\delta}.
\end{equation}
\end{motionlemma}
\begin{proof}
Fix $b\le R\le B$. By \eqref{coreradius},
$\overline B_\delta(p)\subset B_b(0)\subseteq B_R(0)$.
The dipole is harmonic on each side of the core sphere.
Green's formula on the two regions gives
\[
 \int_{B_R(0)}\nabla u\cdot\nabla\Phi_\delta\dd x
 =\int_{|x|=R}u\,\partial_{\mathbf n}\Phi_\delta\dd A
  +\frac{n}{\delta^n}\int_{|x-p|=\delta}u\,\theta\dd A .
\]
Here $\mathbf n$ is the outer unit normal. The inner term is the
difference of radial derivatives, $\theta/\delta^n$ on the inside
and $(1-n)\theta/\delta^n$ on the outside. For Lipschitz $u$,
extend and mollify to obtain the formula by uniform convergence
and local $H^1$ convergence.

Taking $u=1$ in this identity shows that the outer normal
derivative has integral zero. For $z=x\cdot e$ on $|x|=R$,
\[
 R|x-p|^{n+2}\partial_{\mathbf n}\Phi_\delta
 =(n-2)rz^2-(n-1)(R^2+r^2)z+nrR^2=:Q_R(z).
\]
In dimension one this vanishes at both endpoints. For $n\ge2$,
\[
 Q_R'(z)\le -(n-1)(R-r)^2-2rR<0,\qquad
 Q_R(\pm R)=\mp(n-1)R(R\mp r)^2 .
\]
Let $z_*$ be the unique zero in $[-R,R]$. By \eqref{ord} at $c=0$, $u$ is
constant on each latitude and nondecreasing in $z$. Subtract its value at height
$z_*$ from $u$ in the outer integral. The integral is unchanged
and its integrand is now nonpositive.

The weight $\rho$ is a mixture of the indicators of $B_R(0)$,
with mass $\rho(B)$ at $B$ and density $-\rho'(R)$ on $[b,B]$.
The total mass is $\rho(b)=1$. Averaging gives the first bound
in \eqref{core}. Since $\theta$ has mean zero on the core sphere,
we may replace $u$ there by $u-s_0$. Use \eqref{innercontrol}
and the area $n\omega_n\delta^{n-1}$ to finish.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{outward}]
By Lemmas~\ref{reactions} and~\ref{green}, the constant interval
\eqref{plateau} would imply
\[
 \frac{\gamma}{(2B)^n}\frac{P_*-E_--\tau}{s_\varepsilon}
 \le n^2\omega_n\,\frac{\varepsilon\alpha_0}{\delta}
       +\frac{\kappa\delta^{1-n}}{2\varepsilon}.
\]
The penalty parameter has disappeared. It may be chosen anew
for each tilt and core radius.

For $\alpha>0$ keep $\delta$ fixed as in \eqref{coreradius}
and let $\varepsilon\to0$. Both terms on the right tend to zero
since $\kappa=(W+2)\varepsilon^2/(r_1-r_0)$.

For $\alpha=0$ choose $0<h<\min\{s,b-r_1\}$ and set $\delta=h$.
The right hand side becomes
\[
 n^2\omega_n\varepsilon+
 \frac{(\omega_n+2)h}{2\varepsilon(r_1-r_0)} .
\]
First let $h\to0$ with $\varepsilon$ fixed, then let
$\varepsilon\to0$. In both cases the left hand side tends to
$\gamma P_*/((2B)^n s)>0$. This contradiction excludes
\eqref{plateau} and proves strict decrease.
\end{proof}

\sect{Equality and antipodal centers}

\begin{theorem}\label{rigidity}
Let $n\ge1$, let $\rho$ satisfy \eqref{weight}, and fix
$\alpha,\beta\ge0$ and $s>0$. For any feasible pair of equal
center norms $|p|=|q|\le b$,
\[
 q\ne-p\quad\Longrightarrow\quad P(p,-p)<P(p,q).
\]
Consequently, if $\alpha+\beta+s\le2b$, then for any unit vector
$e$ and any $|p|,|q|\le b$,
\begin{equation}\label{diameters}
 P(p,q)=P(be,-be)\quad\Longleftrightarrow\quad |p|=b\ \text{ and }\ q=-p .
\end{equation}
\end{theorem}

For two point plates the conclusion applies to every positive
difference $s\le2b$. In particular the diameter in Corollary~\ref{point}
is necessary for equality, up to the choice of direction.

\begin{proof}
We first record the local argument used to rule out ties in a
polarization. It needs only the Lipschitz regularity of a minimizer
and the freedom to make one-sided variations in the Sobolev problem.

\paragraph{A local minimum test.}
Suppose $f$ is Lipschitz and nonnegative near $c\in\Om$, $f(c)=0$
and, for all sufficiently small $r>0$,
\begin{equation}\label{radialtest}
 \int_{B_r(c)}\rho(x)\nabla f(x)\cdot(x-c)\dd x\le0.
\end{equation}
Then $f$ vanishes near $c$. Indeed $g=\rho f$ is locally Lipschitz.
With $C$ a local bound on $|\nabla V|$, the product rule gives
\[
 \int_{B_r(c)}\nabla g(x)\cdot(x-c)\dd x
 \le Cr\int_{B_r(c)}g(x)\dd x.
\]
Set $\mathcal M(r)=\int_{B_1(0)}g(c+ry)\dd y$. For each fixed $r>0$ the
exceptional set of nondifferentiability pulls back to a null set.
The Lipschitz bound permits differentiation under the integral,
so a change of variables gives
\[
 \mathcal M'(r)=r^{-n-1}\int_{B_r(c)}\nabla g(x)\cdot(x-c)\dd x\le C \mathcal M(r).
\]
Thus $e^{-Cr}\mathcal M(r)$ is nonincreasing and continuous at zero with
value zero. Nonnegativity and continuity give the assertion.

If $v$ is a Lipschitz minimizer of \eqref{hard} and $v(c)<U(c)$,
then \eqref{radialtest} holds for $v$. Indeed, add a small positive
multiple of $(r^2-|x-c|^2)_+$. The upper slack persists throughout
the small closed ball. The first variation is $-4$ times the
integral in \eqref{radialtest}. If $v(c)>L(c)$, subtracting the
same test gives the reverse sign. These trials need only belong
to $H^1(\Om)$.

\paragraph{Folding the plates.}
Assume $|p|=|q|\le b$, $q\ne-p$, and equality of the two finite
values. Let $\sigma$ be reflection in the plane normal to $p+q$ through
zero and let $H_+=\{x:x\cdot(p+q)>0\}$. We have $\sigma p=-q$, $\sigma q=-p$,
and both centers lie in $H_+$. Polarize the minimizer $u$ for $p,q$
as in Section~5. For $x\in H_+$ the resulting function $v$ satisfies
\[
 v(x)=\max\{u(x),u(\sigma x)\},\qquad
 v(\sigma x)=\min\{u(x),u(\sigma x)\}.
\]
The unit Lipschitz bound holds on either closed half and hence across
the plane by splitting a segment there. For $x\in H_+$, $x$ is closer than $\sigma x$ to both $p$ and $q$.
If $\sigma x$ belongs to either old plate, then so does $x$.
Thus sorting the two values preserves the high plate at $p$ and
puts the low plate at $-p$, even if a plate crosses the plane. The energy is unchanged.
By equality and Corollary~\ref{plates}, $v$ minimizes the full
Sobolev obstacle problem with the profiles \eqref{collars} at
$p,-p$. Write $L,U$ for these obstacles.

It remains to distinguish the two values at a point and its
reflection. Along the segment between the plates, strict order
would prevent the original minimizer from switching from the
larger branch to the smaller one. We show that any tie would
propagate to an endpoint, where it is impossible.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.93cm,font=\small]
\definecolor{low}{RGB}{153,69,23}
\definecolor{chord}{RGB}{12,104,94}
\foreach \shift/\titletext in {0/Original pair,8/Polarized pair}{
 \begin{scope}[xshift=\shift cm]
  \node[font=\small\bfseries] at (0,3.52) {\titletext};
  \draw[black!55] (0,0) circle (3.16);
  \draw[black!48,dashed] (0,0) circle (2.5);
  \draw[black!65] (-3.4,0)--(3.4,0);
  \fill (0,0) circle (1pt) node[below left] {$0$};
  \draw[ink,fill=ink!16] (-2,1.5) circle (.56);
  \fill[ink] (-2,1.5) circle (1.3pt) node[below] {$p$};
  \draw[chord,line width=1.1pt] (-1.44,1.5)--(1.60,1.5);
  \fill[chord] (-1.44,1.5) circle (1.5pt) node[above right] {$x_p$};
  \fill[chord] (1.60,1.5) circle (1.5pt) node[above left] {$x_q$};
  \draw[densely dotted,black!60] (.45,1.5)--(.45,-1.5);
  \fill (.45,1.5) circle (1.2pt) node[above] {$x$};
  \fill (.45,-1.5) circle (1.2pt) node[below] {$\sigma x$};
 \end{scope}
}
\draw[low,fill=low!13] (2,1.5) circle (.40);
\fill[low] (2,1.5) circle (1.3pt) node[below left=0.22cm] {$q$};
\begin{scope}[xshift=8cm]
 \draw[low,fill=low!13] (2,-1.5) circle (.40);
 \fill[low] (2,-1.5) circle (1.3pt) node[above left=0.23cm] {$-p$};
 \draw[low,densely dashed] (2,1.5) circle (.40);
 \draw[black!60,dashed] (-1.44,-1.5)--(1.60,-1.5);
 \node[below] at (-.72,-1.5) {$\sigma I$};
 \node[below] at (-.72,1.5) {$I$};
\end{scope}
\end{tikzpicture}
\caption{Reflection $\sigma$ in the horizontal line sends $q$ to $-p$.
The segment $I$ joins the facing edges of the original plates.
On $I$ the larger value belongs to the upper half after polarization.
The gray dashed circles mark the allowed radius for the centers.}
\label{chordfig}
\end{figure}

\paragraph{The facing segment.}
On the segment from $p$ to $q$ take $x_p$ at distance $\alpha$ from
$p$ and $x_q$ at distance $\beta$ from $q$. Feasibility puts them in
this order with $|x_p-x_q|\ge s$. The segment $I=[x_p,x_q]$ lies in
$\Om\cap H_+$ as in Figure~\ref{chordfig}. For every $x\in I$,
\[
 |\sigma x-p|>|x-p|\ge\alpha,\qquad
 |x+p|>|\sigma x+p|=|x-q|\ge\beta.
\]
In particular $U(x)>0$ and $L(\sigma x)<s$. We claim
\begin{equation}\label{notie}
 0\le v(\sigma x)<v(x)\le s\qquad(x\in I).
\end{equation}

First $v(x)>0$ on $I$. Its zero set is relatively closed and,
by the local minimum test with upper slack, relatively open.
It misses $x_p$ since $v(x_p)=s$. Likewise $s-v(\sigma x)>0$ on $I$ by
lower slack at $\sigma x$ and $v(\sigma x_q)=0$. Now at a tie
$v(x)=v(\sigma x)=z$ we have $0<z<s$. The strict distance inequalities
and the linear parts of \eqref{collars} imply
\[
 L(\sigma x)<z<U(x).
\]
Indeed $L(x)\le z\le U(\sigma x)$. If $L(\sigma x)>0$, then $L(\sigma x)<L(x)$.
If $U(x)<s$, then $U(\sigma x)<U(x)$. The remaining cases follow from
$0<z<s$.

The positive variation at $x$ and the negative variation at $\sigma x$
give \eqref{radialtest} for $f=v-v\circ\sigma$ at $x$, by reflection
in the second integral and radial symmetry of $\rho$. Since $f$
is nonnegative nearby, the tie set is relatively open in $I$.
It is closed and misses $x_q$, proving \eqref{notie}.

But $u-u\circ\sigma$ is nonnegative at $x_p$ and nonpositive at $x_q$,
so it vanishes somewhere on $I$. There $v$ ties with its reflection,
a contradiction. This proves the strict comparison.

Finally, Corollary~\ref{plates} gives the minimum at every diameter.
Theorem~\ref{outward} forces both center norms of a finite minimizing
pair to be $b$. The strict comparison just proved forces $q=-p$,
which gives \eqref{diameters}.
\end{proof}

The comparison is with the antipodal placement at a common radius.
We do not assert strict monotonicity between arbitrary intermediate
angles. When $\alpha+\beta+s>2b$ all placements are infeasible.

\clearpage
\sect{Sobolev approximation and verification}

\paragraph{Inward approximation.}
For $u\in L^2(\Om)$ and $G\in L^2(\Om;(\R^n)^*)$,
\texttt{h1\_ball\_iff} proves that the following conditions are
equivalent. First, $(u,G)$ belongs to the strong $L^2\times L^2$
closure of the restrictions of $(v,Dv)$ for globally Lipschitz
$v$, with no common bound on their slopes. Second,
\[
 \int_\Om \varphi\,G[a]\dd x=-\int_\Om u\,D\varphi[a]\dd x
 \quad(\varphi\in C_c^\infty(\Om),\ a\in\R^n).
\]
The forward implication follows by integration by parts for
Lipschitz functions and continuity
of both pairings in $L^2$.

For the converse use the geometry of the ball. Extend $u,G$ by zero as separate $L^2$ fields. Take
$\tfrac12<c<1$ and a nonnegative smooth kernel $k$ of integral one
supported in $\overline B_\delta(0)$ with $\delta<(1-c)B$. Then
\[
 v(x)=(k*u)(cx),\qquad Dv(x)=c\,(k*G)(cx)\quad(x\in\Om).
\]
Indeed, $y\mapsto k(cx-y)$ is an interior test. Its derivative in
$y$ cancels the minus sign in the weak identity. The function $v$
is smooth and compactly supported on $\R^n$, hence globally Lipschitz.

For either field, the averaging operator $T f=(k*f)(c\,\cdot)$
satisfies
\[
 \|Tf\|_{L^2(\Om)}^2\le c^{-n}\|f\|_{L^2(\R^n)}^2
 \le 2^n\|f\|_{L^2(\R^n)}^2
\]
by Jensen's inequality and a change of variables. For continuous
compactly supported fields the error on $\Om$ tends uniformly to
zero as $c\uparrow1$, since the sampling distance is at most
$(1-c)B+\delta$. Density gives $L^2$ convergence for both fields
with the same $c,k$. The extra factor $c$ in the derivative tends
to one. No trace condition enters. The equality of the two infima,
including the empty case, is \texttt{M\_eq\_weakValue}.

\paragraph{What Lean checks.}
The proofs~\cite{Archive} use Lean~4.33.1 and Mathlib revision \texttt{0df444a}.
All names below are in the namespace \texttt{Weighted}.
The declaration \texttt{Shells.obstacle\_weak} gives
Theorem~\ref{main} with distributional derivatives.
The proof \texttt{Shells.neumann} follows Section~4, including
the unrestricted tests in \eqref{neumann}. The alternative
\texttt{Shells.penalized} proves Proposition~\ref{select} directly
by estimating the energy of the Gaussian averages. The written
proof of the comparison uses only the first route.

The declarations \texttt{Shells.plates} and \texttt{Shells.points}
give Corollaries~\ref{plates} and~\ref{point}.
The interval calculation is \texttt{interval\_plate\_value}.

\paragraph{Checking strictness and equality.}
Theorem~\ref{outward} is
\texttt{Shells.plates\_strict}. The table locates the main steps of
Theorems~\ref{outward} and~\ref{rigidity}.
\begin{center}
\small
\begin{tabular}{@{}p{.35\linewidth}p{.61\linewidth}@{}}
\hline
\textbf{Step in Section~7} & \textbf{Lean declarations} \\
\hline
\ref{tilt}\quad Cost of the tilt & \texttt{Shells.tilt\_bounds}, \texttt{Shells.proxy\_lower},\\
 & \texttt{Shells.proxy\_upper}\\
\ref{choice}\quad Choice of center & \texttt{Shells.soft\_witness}, \texttt{Domain.tilt\_core}\\
\ref{reactions}\quad Reactions & \texttt{Ordered.tilt\_slope}, \texttt{Ordered.tilt\_moment\_lower}\\
\ref{green}\quad Core and boundary & \texttt{dipole\_ball\_bound}, \texttt{Shells.uniform\_dipole}\\
\hline
\textbf{Step in Section~8} & \textbf{Lean declaration}\\
\hline
Local minimum test & \texttt{Shells.local\_zero}\\
No change of branch & \texttt{Shells.no\_switch}\\
Strict angular comparison & \texttt{Shells.plate\_strict\_angular}\\
Classification \eqref{diameters} & \texttt{Shells.plate\_minimum\_iff}\\
\hline
\end{tabular}
\end{center}
In \eqref{core} Lean uses a larger constant times
$\varepsilon\alpha_0/\delta$, sufficient for both limits. It allows
Lipschitz constant two for the tilted profiles, and chooses
$\delta<B-b$ so that
\texttt{Domain.tilt\_core} applies uniformly to every $|p|\le b$.
In Lemma~\ref{choice} the smaller range $|p|\le r_1$ makes
\eqref{coreradius} sufficient. Both proofs impose the unit
Lipschitz bound on the plate problem.

\paragraph{Capacity.}
For the comparison in Section~6, \texttt{Shells.capacity\_comparison}
uses the same shrinking collars. In place of weak compactness,
\texttt{capacity\_compact} takes near-minimizers of the graph norm in
nested convex classes. The midpoint identity gives strong $L^2$
convergence of the functions and their gradients.

\paragraph{Origins and methodology.}
The point problem arose in \cite{Kolli} after the author's
\href{https://github.com/lefttosolve2/open-math-agents/pull/294890}{Left to Solve proposal \#294890}
on the Lieb--Oxford constant. The author proposed treating the
Gaussian comparison separately and asked whether outward motion
is strict and every minimizing pair is antipodal. The proof here
is independent of the companion paper.

OpenAI Codex assisted with the derivations and literature search,
drafted the manuscript and generated the Lean proofs and verification
scripts. A review by Claude suggested the capacity question.
AI reviews drew attention to the mirror motion in \cite{PG}.
Comments by Claude and Gemini informed the exposition of the comparison,
strictness and equality arguments.
Section~9 specifies the scope of formal verification. Independent
human specialist review is pending.

\end{document}